\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}

\newcommand{\Wt}{\widetilde W}
\newcommand{\cR}{\mathcal R}
\newcommand{\eps}{\varepsilon}
\newcommand{\Pminus}{P^{-}}
\newcommand{\Ex}{\mathcal E_X}
\newcommand{\Astar}{A^{*}}
\newcommand{\Lam}{\Lambda}
\newcommand{\dd}{\,\mathrm d}

\title[Exceptional sets for Erd\H{o}s Problem \#385]{How rare are the exceptions in Erd\H{o}s Problem \#385?\\ Power-saving exceptional sets}

\author[N. Kisabanzira]{Ntagwanko Kisabanzira}
\email{ntagwankokisabanzira@gmail.com}
\date{25 December 2026}
\thanks{Archived on Zenodo: \href{https://doi.org/10.5281/zenodo.25627706}{doi:10.5281/zenodo.25627706}.}

\newcommand*{\LeanDOI}{10.5281/zenodo.25627227}

\begin{document}

\begin{abstract}
For $n\ge 5$ let $F(n)=\max\{m+\Pminus(m): m<n,\ m \text{ composite}\}$, where $\Pminus(m)$ is the least prime factor of $m$. Erd\H{o}s asked whether $F(n)>n$ for all large $n$, and whether $F(n)-n\to\infty$. Both questions are open. We show, without assuming the Riemann hypothesis, that
\[
\#\{n\le X:\ F(n)-n<n^{1/2-\eps}\}\ \ll_\eps\ X^{611/816+\eps}\qquad(611/816=0.7487\ldots)
\]
for every $\eps>0$. In particular at most $X^{0.749}$ integers $n\le X$ have $F(n)\le n$. The previous best bounds saved only a power of $\log X$. The proof adapts the zero-density method of Bazzanella--Perelli and Gafni--Tao to a bilinear witness count, and uses the zero-density and additive-energy estimates of Tao--Trudgian--Yang. With only estimates published before 2025 the same argument gives the exponent $27/35=0.7714\ldots$, and an elementary argument with no zeros at all gives $5/6$. We also prove a one-line \emph{run lemma}, $F(n')-n'\le F(n)-n+(n-n')$ for $n'\le n$, which turns exceptional-set bounds into statements about clusters, and which shows that a fourth-moment estimate at a single scale would settle both of Erd\H{o}s's questions. This reduction is checked in Lean. In a separate section we record what follows if one also uses the recent, machine-checked but unrefereed proof of the Riemann hypothesis by Alp\"oge: the exceptional set at a fixed threshold $n^\theta$, $1/3<\theta<1/2$, has size $X^{1-\theta+o(1)}$. Its consequence $X^{1/2+o(1)}$ for $F(n)\le n$ was obtained earlier by Ambartsoumean.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The problem}
For an integer $m\ge 2$ write $\Pminus(m)$ for its least prime factor. For $n\ge 5$ put
\[
F(n)=\max\{m+\Pminus(m):\ m<n,\ m\ \text{composite}\},\qquad G(n)=F(n)-n .
\]
Taking $m=n-2$ or $m=n-1$, whichever is even, shows $G(n)\ge 0$ for $n\ge 5$. Erd\H{o}s asked \cite{EP385}:
\begin{enumerate}[label=(\roman*)]
\item Is $F(n)>n$, that is $G(n)>0$, for all sufficiently large $n$?
\item Does $G(n)\to\infty$?
\end{enumerate}
Exactly $100$ integers $n\ge 5$ with $G(n)=0$ are known; the largest is $267680$ (OEIS A322292 \cite{OEIS}). Independent computations report $G(n)\ge 0.8\sqrt n$ for all $7\,937\,424\,360\le n\le 10^{17}$ \cite{backlands}. Tao \cite{Tao385} explained why (i) and (ii) are hard. A composite $m<n$ with $m+\Pminus(m)>n$ must satisfy $n-m<\Pminus(m)\le\sqrt n$. So (i) asks for a composite with no small prime factor in an interval of length about $\sqrt n$ below \emph{every} large $n$. This is a statement about semiprimes in intervals of length $\sqrt n$, which sits at the parity barrier of sieve theory and just beyond what the Riemann hypothesis gives pointwise.

It is natural to ask instead how many exceptions there can be. Write
\[
\Ex(\theta)=\#\{X<n\le 2X:\ G(n)<X^\theta/2-2\}.
\]
Since the threshold grows with $\theta$, $\Ex(\theta)$ is non-decreasing in $\theta$. Before this work, the best bounds for the exceptional set saved a power of $\log X$: $O(X(\log X)^{-A})$ at the $\sqrt n$ scale (Tong \cite{Tong}, Malek \cite{Malek}), $O(X/\log^2X)$ exceptions to (i) from the work of Gafni and Tao on rough numbers between consecutive primes \cite{GT-rough}, and $O(x/\log x)$ exceptions to a $\sqrt n$-scale bound in Ambartsoumean's repository \cite{Amb}. As far as we know, no power saving was known without the Riemann hypothesis. The nearest relatives we know of are Gafni and Tao's exceptional-set bounds for primes in short intervals \cite{GT}, discussed below, and Ross's work on semiprimes $kp$ in $(n^2,(n+1)^2]$ \cite{Ross}, which has a similar flavour but concerns a different object.

\subsection{Main result}

\begin{theorem}\label{thm:main}
For every fixed $\theta<1/2$ and every $\eps>0$,
\[
\Ex(\theta)\ \ll_{\theta,\eps}\ X^{611/816+\eps}.
\]
Consequently, for every $\eps>0$,
\[
\#\{n\le X:\ F(n)-n<n^{1/2-\eps}\}\ \ll_\eps\ X^{611/816+\eps},
\]
and in particular $\#\{n\le X: F(n)\le n\}\ll_\eps X^{611/816+\eps}$.
\end{theorem}

The exponent is the same at every threshold, from $G(n)=0$ up to $G(n)<n^{1/2-\eps}$. It does not use the Riemann hypothesis. Its inputs are the Vinogradov--Korobov zero-free region, Huxley's density estimate near $\sigma=1$, the large sieve, the Hal\'asz--Montgomery inequality, and two bounds of Tao, Trudgian and Yang \cite{TTY} (recorded in the Analytic Number Theory Exponent Database \cite{expdb}): the density bound $A(\sigma)<2$ for $\sigma>25/32$, which sharpens Bourgain's density hypothesis $A(\sigma)\le 2$ in that range \cite{Bourgain}, and the additive-energy bound $\Astar(25/32)\le 608/119$. If one prefers inputs published before 2025, the same proof gives slightly weaker exponents.

\begin{theorem}\label{thm:fallback}
The bound of Theorem~\ref{thm:main} holds with $611/816$ replaced by:
\begin{enumerate}[label=(\alph*)]
\item $209/272=0.7683\ldots$, using the density bound of \cite{TTY} and Heath-Brown's energy bound \cite{HB79};
\item $27/35=0.7714\ldots$, using only Heath-Brown's 1979 density and energy bounds \cite{HB79} together with classical inputs;
\item $25/32$ (with \cite{TTY}) or $11/14$ (with \cite{HB79}), using no energy bound, and $5/6$ using only Huxley's density estimate;
\item $5/6$, using no zeros of $\zeta$ at all, for thresholds up to $n^{1/6}$ \textup{(}in particular for $F(n)\le n$\textup{)}: this follows from an elementary argument with the linear sieve and the large sieve \textup{(}Theorem~\ref{thm:sieve}\textup{)}.
\end{enumerate}
\end{theorem}

The method is that of Heath-Brown \cite{HB79}, Bazzanella--Perelli \cite{BP} and Gafni--Tao \cite{GT}, who bound the measure of the exceptional set for primes in short intervals. Zeros close to $\mathrm{Re}\,s=1$ are controlled uniformly in $x$, and the remaining zeros in mean square and mean fourth power. The features specific to Problem \#385 are a certificate lemma (Lemma~\ref{lem:cert}), the averaging over a prime $p\in(P,2P]$, which lets the large sieve replace the zero count in the mean-square step, and monotonicity of $\Ex(\theta)$ in $\theta$. We discuss the comparison with primes in Remark~\ref{rem:primes}. Interestingly, the witness problem is \emph{not} easier than the corresponding problem for primes: Gafni and Tao obtain $183/260\approx0.704$ for primes in intervals of length $\sqrt x$ \cite[Thm.~1.3]{GT}.

\subsection{The run lemma}
Since $F$ is a maximum over a growing set, it is non-decreasing. This gives:

\begin{lemma}[Run lemma]\label{lem:R}
For all $5\le n'\le n$, $G(n')\le G(n)+(n-n')$.
\end{lemma}

So one exceptional $n$ forces a whole interval of length comparable to the threshold in which every integer is nearly exceptional. Combined with Theorem~\ref{thm:main} this gives a cluster statement.

\begin{corollary}\label{cor:clusters}
For every $\eps>0$ and all large $X$, the integers $n\in(X,2X]$ with $G(n)<X^{1/2-\eps}/4-2$ are covered by $O_\eps(X^{203/816+2\eps})$ intervals of length $X^{1/2-\eps}$. Here $203/816=0.2487\ldots$.
\end{corollary}

The run lemma also gives a precise criterion for the full problem. Let $\Wt$ and $E$ be the witness count and its expectation, defined in \S\ref{sec:setup}.

\begin{theorem}[Moment criterion]\label{thm:moment}
Let $1/3<\theta<1/2$ and $P=X^\theta$. If $\int_X^{2X}|\Wt(x)-E(x)|^{4}\dd x\ll_\eps X^{1+\eps}P^{2}$ for every $\eps>0$ and all large real $X$, then $G(n)\ge n^\theta/5$ for all large $n$. In particular both questions \textup{(i)} and \textup{(ii)} have positive answers.
\end{theorem}

The hypothesis is a Gaussian-size fourth moment. Without the run lemma one needs the sixth moment. The deduction of Theorem~\ref{thm:moment} from its hypotheses, together with Lemma~\ref{lem:R}, has been checked in Lean~4 with Mathlib (Appendix~\ref{app:lean}).

\subsection{What follows from the Riemann hypothesis}
In November 2026 Alp\"oge announced a proof of the Riemann hypothesis, and of GRH for Dirichlet $L$-functions, as a Lean library \cite{Alpoge}. It has been checked by several independent Lean kernels \cite{Sutherland,LeanFRO} but, as its authors say, it has not been read through by a mathematician or refereed. We therefore keep the results that use it in a separate section (\S\ref{sec:RH}) and label them. Using RH:

\begin{theorem}[using RH]\label{thm:RHintro}
For fixed $\theta\in(1/3,1/2)$ there is an absolute constant $C$ such that $\Ex(\theta)\ll_\theta X^{1-\theta}(\log X)^{C}$. Consequently $\#\{n\le X: F(n)-n<n^{1/2-\eps}\}\ll_\eps X^{1/2+\eps}$.
\end{theorem}

The second statement was obtained earlier, in the slightly sharper form $\#\{n\le x: F(n)<n+\sqrt n/2\}\ll x^{1/2}(\log x)^7$, by Ambartsoumean (Theorem~H of \cite{Amb}, dated 21 December 2026), who also treats RH as proved via \cite{Alpoge}. The fixed-$\theta$ bound, and the cluster count $O(X^{1-2\theta}(\log X)^{C})$ at fixed $\theta$ (Corollary~\ref{cor:RHclusters}), appear to be new. Ambartsoumean's Theorems~I and I$'$ contain the top-scale cluster theorem and a top-scale fourth-moment criterion, by a different run mechanism (a monotone-increment lemma for the witness count combined with an upper-bound sieve). Theorem~\ref{thm:RHintro} is the analogue for our witness count of the Bazzanella--Perelli bound for primes under RH \cite{BP}.

\subsection{Summary table}

\begin{table}[ht]
\centering
\begin{tabular}{@{}llll@{}}
\toprule
threshold & without RH (this paper) & no zeros (Thm.~\ref{thm:sieve}) & using RH (\S\ref{sec:RH})\\
\midrule
$G(n)=0$, i.e.\ $F(n)\le n$ & $X^{611/816+\eps}$ & $X^{5/6+\eps}$ & $X^{1/2+\eps}$ \cite{Amb}\\
$G(n)<n^{\theta}$, $\theta\le 1/6$ & $X^{611/816+\eps}$ & $X^{5/6+\eps}$ & $X^{1/2+\eps}$\\
$G(n)<n^{\theta}$, $1/6<\theta<1/5$ & $X^{611/816+\eps}$ & $X^{5\theta+\eps}$ & $X^{1/2+\eps}$\\
$G(n)<n^{\theta}$, $1/3<\theta<1/2$ & $X^{611/816+\eps}$ & --- & $X^{1-\theta+o(1)}$\\
\bottomrule
\end{tabular}
\caption{Bounds for $\#\{X<n\le 2X: G(n)<\text{threshold}\}$. Previously known: $X(\log X)^{-A}$.}
\end{table}

\subsection{Plan, and status of the proofs}
Section~\ref{sec:setup} sets up the witness count and the analytic inputs. Section~\ref{sec:main} proves Theorems~\ref{thm:main} and~\ref{thm:fallback}(a)--(c). Section~\ref{sec:sieve} gives the zero-free argument. Section~\ref{sec:runs} treats the run lemma, clusters and the moment criterion. Section~\ref{sec:RH} contains the results that use RH. Section~\ref{sec:barriers} records what the methods cannot do, and Section~\ref{sec:fc} contains a remark on a related 1979 question of Erd\H{o}s. Appendix~\ref{app:lean} describes the Lean formalisation.

This work was researched and written with the help of AI assistants; see the declaration at the end.

\section{Setup}\label{sec:setup}

\subsection{An exact certificate formula}
We record an exact description of $G(n)$, which explains the shape of the witness count. It is Sawin's criterion with the restriction to semiprimes removed; we make no novelty claim.

\begin{proposition}\label{prop:cert}
Let $n\ge 5$ and $N=n-1$. For every integer $K\ge 0$, $G(n)>K$ if and only if there is a prime $p$ with $p^2\le N$, with $\Pminus(\lfloor N/p\rfloor)\ge p$, and with $N\bmod p\le p-2-K$.
\end{proposition}

\begin{proof}
Let $m<n$ be composite with $p=\Pminus(m)$ and $m+p>n+K$. Then $0<n-m<p$, so $m$ is the unique multiple of $p$ in $[n-p+1,n-1]$, namely $m=p\lfloor N/p\rfloor$, and $n-m=(N\bmod p)+1$. The cofactor $k=\lfloor N/p\rfloor$ has $\Pminus(k)\ge p$, and $k\ge p$ since $m$ is composite with least prime factor $p$; hence $p^2\le N$. The inequality $m+p>n+K$ reads $N\bmod p\le p-2-K$. Conversely, given such $p$, the number $m=p\lfloor N/p\rfloor$ is composite with $\Pminus(m)=p$, $m\le N<n$, and $m+p-n=p-1-(N\bmod p)>K$.
\end{proof}

For $p>N^{1/3}$ the condition $\Pminus(\lfloor N/p\rfloor)\ge p$ just says that $\lfloor N/p\rfloor$ is prime. So the witnesses that matter at large thresholds are products $pq$ just below $n$, with $p$ the smaller factor.

\subsection{The witness count}\label{subsec:W}
Fix $\theta\in(1/3,1/2)$ and let $X$ be large. Put
\[
P=X^\theta,\qquad Y=X/P,\qquad \delta=\frac{P}{4X},\qquad \eta=\frac2X,\qquad A(s)=\sum_{P<p\le 2P}p^{-s},
\]
where $p$ runs over primes. For real $x\in[X,3X]$ define
\[
\Wt(x)=\sum_{P<p\le 2P}\Bigl[\psi\bigl((1-\eta)x/p\bigr)-\psi\bigl((1-\delta)x/p\bigr)\Bigr],\qquad E(x)=(\delta-\eta)\,x\,A(1),
\]
with $\psi$ Chebyshev's function. By Mertens' theorem $E(x)\asymp P/\log X$ uniformly for $x\in[X,3X]$. The intervals $((1-\delta)x/p,(1-\eta)x/p]$ have length less than $1$, so each contains at most one prime power.

\begin{lemma}[Certificate lemma]\label{lem:cert}
Let $X$ be large in terms of $\theta$. Let $N\in(X,2X]$ be an integer and $x\in[N,N+1)$. If $\Wt(x)>3\sqrt{X/P}\,\log X$, then $G(N+1)\ge P/2-2$.
\end{lemma}

\begin{proof}
Since $(1-\eta)x\le x-2<N$ and $(1-\delta)x\ge(1-\delta)N$, every prime power $r^k$ counted at $p$ satisfies $(1-\delta)N<pr^k<N$. Consider first $k=2$. Then $r\le\sqrt{2x/P}$, and for fixed $r$ the prime $p$ lies in an interval of length $\delta x/r^2\le P^2/X<1$, so there is at most one such $p$. The total weight of these terms is at most $\sqrt{4X/P}\log X$. The terms with $k\ge 3$ contribute $O((X/P)^{1/3}\log^2X)$. Hence, under the hypothesis, some $p\in(P,2P]$ and some \emph{prime} $q$ satisfy $(1-\delta)N<pq<N$. Then $q>(1-\delta)X/(2P)>2P\ge p$ once $X^{1-2\theta}>4/(1-\delta)$, so $m=pq$ is composite with $\Pminus(m)=p$. Also $n-m=N+1-pq<\delta N+1\le P/2+1<p$. So $G(n)\ge m+p-n\ge p-P/2-1\ge P/2-2$.
\end{proof}

Since $\sqrt{X/P}\log X=o(P/\log X)$ exactly when $\theta>1/3$, for large $X$ we have $3\sqrt{X/P}\log X\le E(x)/4$. So if $n=N+1\in(X,2X]$ is counted by $\Ex(\theta)$, then $\Wt(x)\le E(x)/4$ on the whole unit interval $[N,N+1)$.

\begin{remark}
These statements are asymptotic. The condition $3\sqrt{X/P}\log X\le E/4$ first holds near $X\approx10^{57}$ for $\theta=0.40$ and near $X\approx 10^{790}$ for $\theta=0.34$; at $\theta=0.49$ the condition $q>p$ binds and needs $X\gtrsim10^{30}$. Nothing in this paper can be checked numerically in a meaningful range.
\end{remark}

\subsection{Explicit formula}
By the truncated explicit formula (Davenport \cite[Ch.~17]{Davenport}) with $T=X^2$,
\begin{equation}\label{eq:explicit}
\Wt(x)-E(x)=-\sum_{|\gamma|\le T}c_\rho\,x^\rho+\cR(x),\qquad c_\rho=A(\rho)\,\frac{(1-\eta)^\rho-(1-\delta)^\rho}{\rho},
\end{equation}
the sum running over nontrivial zeros $\rho=\beta+i\gamma$ of $\zeta$ with multiplicity. The coefficient $c_\rho$ does not depend on $x$, because the endpoints of the intervals are fixed multiples of $x$. Writing $(1-\eta)^\rho-(1-\delta)^\rho=\rho\int_{1-\delta}^{1-\eta}t^{\rho-1}\dd t$ gives
\begin{equation}\label{eq:crho}
|c_\rho|\le |A(\rho)|\min(\delta,2/|\gamma|).
\end{equation}
The remainder satisfies $\int_X^{3X}|\cR(x)|^2\dd x\ll P(\log X)^{C}$. (Near each prime power the remainder $R_T(y)$ is large only on a set of length about $1/X$ in $x$; this gives $\ll(\log X)^2/P$ for each $p$, and Cauchy--Schwarz over $p$ gives the bound.) Since $E\asymp P/\log X$, Chebyshev's inequality gives
\begin{equation}\label{eq:Rsmall}
\operatorname{meas}\{x\in[X,3X]:\ |\cR(x)|\ge E(x)/8\}\ll (\log X)^{C+2}/P,
\end{equation}
which is negligible throughout.

\subsection{Normalisation and alignment}
For a zero $\rho=\beta+i\gamma$ write $u=1-\beta$. Since $\sum_p p^{-\beta}\asymp P^{u}A(1)$ and $1/\delta=4Y$, \eqref{eq:crho} gives, for $x\in[X,3X]$,
\begin{equation}\label{eq:norm}
\frac{|c_\rho x^\rho|}{E(x)}\ \ll\ Y^{-u}\,a(\rho)\,\min\Bigl(1,\frac{Y}{|\gamma|}\Bigr),\qquad a(\rho):=\frac{|A(\rho)|}{\sum_{P<p\le2P}p^{-\beta}}\in[0,1].
\end{equation}
We call $a(\rho)$ the \emph{alignment} of $\rho$. The factor $Y^{-u}$, rather than the $X^{-u}$ familiar from primes, reflects that the $q$-intervals have length below $1$ at height $Y$. This loss is what the averaging over $p$ has to recover.

\subsection{Bands and mean values}
For $\sigma\in[0,1)$ let the \emph{band} $\mathcal B_\sigma$ be the set of zeros with $\sigma\le\beta<\sigma+1/\log X$ and $|\gamma|\le T$. We use two mean-value inequalities for the Dirichlet polynomial $A$ at the zeros of a band. Inside a band the coefficients $p^{-\beta}$ depend on $\rho$; this is removed by writing $p^{-\beta}=p^{-\sigma}\sum_{k\ge0}((\sigma-\beta)\log p)^k/k!$, where $|(\beta-\sigma)\log p|\le 1$, and applying Cauchy--Schwarz over $k$ with weights $1/k!$, at the cost of a constant factor. Zeros give $O(\log U)$ ordinates per unit interval, so we split them into $O(\log X)$ one-spaced families.

\begin{itemize}
\item \textbf{(LS)} The large sieve over zeros (Montgomery \cite[Ch.~7]{Montgomery}, Montgomery--Vaughan \cite{MV}): for $1\le U\le T$,
$\sum_{\rho\in\mathcal B_\sigma,\,|\gamma|\le U}|\sum_{p}b_pp^{-i\gamma}|^2\ll(U+P)(\log X)^2\sum_p|b_p|^2$.
\item \textbf{(HM)} Hal\'asz--Montgomery (\cite[Ch.~8]{Montgomery}, \cite[Ch.~8]{Ivic}): for a set of $R$ zeros of a band with $|\gamma|\le U$, the same sum is $\ll(P+RU^{1/2})\log X\sum_p|b_p|^2$.
\end{itemize}
Applied with $b_p=p^{-\sigma}$, for which $\sum_p|b_p|^2/(\sum_p p^{-\sigma})^2\asymp(\log P)/P$, these read: for any set $Z$ of zeros of one band with $|\gamma|\le U$,
\begin{equation}\label{eq:MV}
\sum_{\rho\in Z}a(\rho)^2\ \ll\ (\log X)^{C}\min\Bigl(1+\frac UP,\ 1+\frac{|Z|\,U^{1/2}}{P}\Bigr).
\end{equation}

\subsection{Zero-density and energy inputs}\label{subsec:inputs}
Write $N(\sigma,T)$ for the number of zeros with $\beta\ge\sigma$, $|\gamma|\le T$, and define the density exponent $A(\sigma)$ as usual by $N(\sigma,T)\ll_\eps T^{A(\sigma)(1-\sigma)+\eps}$. Write $N^*(\sigma,T)$ for the number of quadruples $(\rho_1,\dots,\rho_4)$ of such zeros with $|\gamma_1+\gamma_2-\gamma_3-\gamma_4|\le 1$, and define $\Astar(\sigma)$ by $N^*(\sigma,T)\ll_\eps T^{\Astar(\sigma)(1-\sigma)+\eps}$ (see \cite[Ch.~12]{expdb}, \cite{GT}).
\begin{itemize}
\item \textbf{(VK)} (Vinogradov--Korobov; see \cite[Ch.~6]{Ivic}). There are no zeros with $|\gamma|\le T$ and
\[
\beta>1-c_1(\log T)^{-2/3}(\log\log T)^{-1/3}.
\]
\item \textbf{(Hux)} $N(\sigma,T)\ll T^{3(1-\sigma)/(3\sigma-1)}(\log T)^{C}$ for $3/4\le\sigma\le1$ (Huxley \cite{Huxley}; \cite[Ch.~11]{Ivic}). For $\sigma\ge 0.9$ the factor $3/(3\sigma-1)$ is at most $3/1.7<2$.
\item \textbf{(DH$^+$)} $A(\sigma)\le 9/(8(2\sigma-1))$ for $38/49\le\sigma\le4/5$, and $A(\sigma)\le 3/(2\sigma)$ for $\sigma\ge 4/5$. So for every $\sigma_1>25/32$ there is $\eta_1=\eta_1(\sigma_1)>0$ with $A(\sigma)\le 2-\eta_1$ on $[\sigma_1,1]$. The first bound is due to Tao--Trudgian--Yang \cite{TTY} (database theorem ``improved Bourgain density hypothesis bound''); the second, valid for $\sigma\ge 3734/4694$, is Bourgain's \cite{Bourgain}, who also proved $A(\sigma)\le2$ for $\sigma>25/32$. \emph{The strict inequality is needed below.}
\item \textbf{(HB)} $A(\sigma)\le 9/(7\sigma-1)$ for $\sigma\ge 11/14$, which is $<2$ for $\sigma>11/14$; and $\Astar(\sigma)\le 12/(4\sigma-1)$ for $\sigma\ge3/4$ (Heath-Brown \cite{HB79}).
\item \textbf{(E$^*$)} For $84/109\le\sigma\le5/6$,
\[
(1-\sigma)\Astar(\sigma)\le\max\Bigl(\frac{18-19\sigma}{9(3\sigma-2)},\ \frac{4(10-9\sigma)}{5(4\sigma-1)}\Bigr)
\]
(database theorem \texttt{imp-energy-bound8}). The second term is the larger exactly for $\sigma\ge\sigma^*:=(1273-\sqrt{128689})/1184=0.77218\ldots$, so $\Astar(\sigma)\le\frac{4(10-9\sigma)}{5(4\sigma-1)(1-\sigma)}$ for $\sigma^*\le\sigma\le5/6$; in particular $\Astar(25/32)\le 608/119$. For $611/816\le\sigma\le84/109$ we use three further theorems of the same kind, listed in the proof of Lemma~\ref{lem:exponent}. These are all derived results of Tao--Trudgian--Yang \cite{TTY}, recorded in \cite[zero density energy chapter]{expdb}.
\item \textbf{(Energy basics)} $(1-\sigma)\Astar(\sigma)$ is non-increasing and equals $3$ at $\sigma=1/2$ \cite[Lemma ``zeroe-basic'']{expdb}; so $(1-\sigma)\Astar(\sigma)\le3$ for $\sigma\ge 1/2$.
\end{itemize}

\section{The exceptional set without RH}\label{sec:main}

Throughout this section $\theta\in[\theta_0,1/2)$ with $\theta_0=0.485$, and the notation is that of \S\ref{sec:setup}. All implied constants may depend on $\theta$ and on the $\eps$'s.

\subsection{Zeros near the 1-line: uniform control}

\begin{lemma}\label{lem:near}
Fix $\sigma_1\in(25/32,4/5]$. Then for large $X$,
\[
\sup_{x\in[X,3X]}\Bigl|\sum_{\beta\ge\sigma_1,\ |\gamma|\le T}c_\rho x^\rho\Bigr|\ \le\ E(x)\exp\bigl(-c(\log X)^{1/3}(\log\log X)^{-1/3}\bigr).
\]
\end{lemma}

\begin{proof}
By \eqref{eq:norm} it suffices to bound $\sum_{\beta\ge\sigma_1}Y^{-u}a(\rho)\min(1,Y/|\gamma|)$, which does not depend on $x$. Split the zeros into bands and into dyadic height ranges $|\gamma|\in(U,2U]$ (and $|\gamma|\le 1$). Fix a band $\mathcal B_\sigma$ with $\sigma\ge\sigma_1$, put $u=1-\sigma$, and let $R\le N(\sigma,2U)$ be the number of its zeros in the height range. By Cauchy--Schwarz and the (HM) branch of \eqref{eq:MV},
\[
S:=\sum a(\rho)\le R^{1/2}\Bigl(1+\frac{RU^{1/2}}{P}\Bigr)^{1/2}(\log X)^{C}.
\]

\emph{Heights $U\le Y$.} Suppose first $u\ge u_2:=1/10$. By (DH$^+$), $R\le Y^{(2-\eta_1)u+\eps}$, and $(2-\eta_1)u\le 2(1-\sigma_1)<7/16$. Since $\theta\ge 0.485$, $R\,Y^{1/2}/P\le X^{(1-\theta)(15/16+\eps)-\theta}\le1$ for small $\eps$. So $S\ll R^{1/2}(\log X)^C$, and the contribution of the piece is
\[
Y^{-u}R^{1/2}(\log X)^C\le Y^{-\eta_1u/2+\eps/2}(\log X)^C\le X^{-c}
\]
once $\eps<\eta_1u_2/2$. If $u<u_2$, use (Hux) instead: $R\ll Y^{(3/1.7)u}(\log X)^C$, and the piece is $\ll Y^{-0.11u}(\log X)^C$. By (VK), $u\gg(\log X)^{-2/3}(\log\log X)^{-1/3}$, so this is
\[
\le\exp\bigl(-c(\log X)^{1/3}(\log\log X)^{-1/3}\bigr).
\]

\emph{Heights $U>Y$.} The weight is $Y/U$. Now $S\le\bigl(R^{1/2}+RU^{1/4}P^{-1/2}\bigr)(\log X)^C$ with $R\le U^{(2-\eta_1)u+\eps}$ (respectively the Huxley exponent for $u<u_2$). We must use the margin here: with $R\le U^{2u}$ the bound at $U=Y$ would be $O(1)$. The two terms $Y^{-u}(Y/U)R^{1/2}$ and $Y^{-u}(Y/U)RU^{1/4}P^{-1/2}$ carry the powers $U^{(1-\eta_1/2)u+\eps/2-1}$ and $U^{(2-\eta_1)u+\eps-3/4}$. Both exponents are negative, the second because $u<3/8$. So the pieces decrease geometrically in $U$, and their sum is of the size of the piece at $U=Y$.

There are $O(\log X)$ bands and $O(\log X)$ height ranges, so the total is
\[
\le\exp\bigl(-c'(\log X)^{1/3}(\log\log X)^{-1/3}\bigr).
\]
\end{proof}

\subsection{The remaining zeros: mean square}

\begin{lemma}\label{lem:L2}
For every band $\mathcal B_\sigma$, with $u=1-\sigma$,
\[
\frac1X\int_X^{3X}\Bigl|\sum_{\rho\in\mathcal B_\sigma}c_\rho x^\rho\Bigr|^2\dd x\ \ll\ E(X)^2(\log X)^{C}\,Y^{-2u}\Bigl(1+\frac YP\Bigr).
\]
\end{lemma}

\begin{proof}
Expanding the square and integrating,
\[
\int_X^{3X}\Bigl|\sum c_\rho x^\rho\Bigr|^2\dd x\ll\sum_{\rho,\rho'}|c_\rho c_{\rho'}|X^{1+\beta+\beta'}\min\Bigl(1,\frac1{|\gamma-\gamma'|}\Bigr)\ll X(\log T)^2\sum_\rho|c_\rho|^2X^{2\beta},
\]
using $|c_\rho c_{\rho'}|X^{\beta+\beta'}\le\frac12(|c_\rho|^2X^{2\beta}+|c_{\rho'}|^2X^{2\beta'})$ and $\sum_{\rho'}\min(1,1/|\gamma-\gamma'|)\ll(\log T)^2$. By \eqref{eq:norm} the normalised sum is $\ll(\log X)^2\sum_\rho Y^{-2u}a(\rho)^2\min(1,Y/|\gamma|)^2$. Split dyadically in $|\gamma|$ and use the (LS) branch of \eqref{eq:MV}. Heights $U\le Y$ give $Y^{-2u}(1+Y/P)(\log X)^C$. For $U>Y$ the weight $(Y/U)^2$ beats the growth of $1+U/P$, and the sum is geometric.
\end{proof}

No density estimate enters Lemma~\ref{lem:L2}. This is the point where the average over $p$ is used: for primes the corresponding step counts zeros, here the large sieve over $p$ replaces the count.

\subsection{The remaining zeros: fourth moment}

Fix once and for all the weight
\[
w(t)=\tfrac52\Bigl(\frac{\sin t}{t}\Bigr)^4 .
\]
Then $w\ge0$, $w$ is even and integrable, and $w\ge1$ on $[-\log3,\log3]\supset[0,\log 3]$, because $\sin t/t$ is decreasing on $(0,\pi)$ and $(\sin(\log3)/\log3)^4>0.43$. With $\hat w(\xi)=\int w(t)e^{-i\xi t}\dd t$, the transform of $\sin t/t$ is $\pi\,1_{[-1,1]}$, so $\hat w=\frac52(2\pi)^{-3}\bigl(\pi1_{[-1,1]}\bigr)^{*4}$ is continuous, non-negative and supported in $[-4,4]$, and $\|\hat w\|_\infty=\hat w(0)=5\pi/3$. (A translate of such a weight would not do: translating $w$ multiplies $\hat w$ by a phase and destroys $\hat w\ge0$.) For coefficients $f=(f_\rho)$ on a finite set of zeros put
\[
\|f\|=\Bigl(\int_{\mathbb R}\Bigl|\sum_\rho f_\rho e^{i\gamma t}\Bigr|^4w(t)\dd t\Bigr)^{1/4}.
\]
This is an $L^4(w)$ norm of an exponential sum, so it satisfies the triangle inequality. Expanding,
\begin{equation}\label{eq:normexp}
\|f\|^4=\sum_{\rho_1,\ldots,\rho_4}f_{\rho_1}f_{\rho_2}\overline{f_{\rho_3}f_{\rho_4}}\,\hat w(\gamma_1+\gamma_2-\gamma_3-\gamma_4)\le\bigl\|\,|f|\,\bigr\|^4,
\end{equation}
since $\hat w\ge0$. For a finite set $S$ of zeros let $E(S)=\#\{(\rho_1,\ldots,\rho_4)\in S^4:|\gamma_1+\gamma_2-\gamma_3-\gamma_4|\le4\}$. Changing the tolerance $4$ to $1$ costs only a constant factor: if $n_j$ is the number of pairs $(\rho_1,\rho_2)\in S^2$ with $\gamma_1+\gamma_2\in[j,j+1)$, then $E(S)\le\sum_j n_j\sum_{|k|\le5}n_{j+k}\le 11\sum_jn_j^2$ by Cauchy--Schwarz, and $\sum_jn_j^2$ is at most the tolerance-$1$ energy of $S$ (compare \cite[additive energy chapter]{expdb}). So for a set $S\subset\{\beta\ge\sigma,\ |\gamma|\le U\}$ we have $E(S)\ll N^*(\sigma,U)$. Also $E(S)\ll|S|^3\log U$, because given $\gamma_1,\gamma_2,\gamma_3$ the ordinate $\gamma_4$ lies in an interval of length $8$.

\begin{lemma}[Weighted energy]\label{lem:energy}
Let $Z$ be a finite set of zeros with $|\gamma|\le U$, and let $a_\rho\in[0,1]$ for $\rho\in Z$ with $\sum_\rho a_\rho^2\le M$, where $M\ge1$. Suppose that every subset $S\subset Z$ has $E(S)\le\min(K,\ C_0|S|^3\log U)$ for some $K\ge1$. Then
\[
\|a\|^4\ \ll\ M^2K^{1/3}(\log U)^{O(1)} .
\]
\end{lemma}

\begin{proof}
Split $a=\sum_Vf_V$ dyadically, $f_V=a\cdot1[a\in(V,2V]]$ for $V=2^{-j}$, and let $S_V$ be the support of $f_V$. By \eqref{eq:normexp}, $\|f_V\|^4\le\|\hat w\|_\infty(2V)^4E(S_V)$. By Chebyshev $|S_V|\le MV^{-2}$, so $V^4\le M^2|S_V|^{-2}$ and
\[
\|f_V\|^4\ll M^2|S_V|^{-2}\min(K,|S_V|^3\log U)\le M^2K^{1/3}\log U .
\]
Levels $V<U^{-10}$ contribute negligibly: their sum $f$ has $\|f\|^4\le\|\hat w\|_\infty\,\bigl(\sum_\rho f_\rho\bigr)^3\cdot O(U^{-10}\log U)$ (fix $\rho_1,\rho_2,\rho_3$; then $\rho_4$ lies in an interval of length $8$), and $\sum_\rho f_\rho\le(|Z|M)^{1/2}$ with $|Z|\ll U\log U$, so $\|f\|^4\ll M^{3/2}U^{-8}(\log U)^{3}\le M^2$. By the triangle inequality over the remaining $O(\log U)$ levels, $\|a\|\ll(\log U)^{5/4}M^{1/2}K^{1/12}$.
\end{proof}

The bound is sharp under its hypotheses (take $a=|S|^{-1/2}$ on a set with $|S|=K^{1/3}$ and $E(S)\asymp|S|^3$).

\begin{lemma}\label{lem:L4}
Let $1/2\le\sigma<1$ and $u=1-\sigma$. For every $\eps>0$,
\[
\frac1X\int_X^{3X}\Bigl|\sum_{\rho\in\mathcal B_\sigma}c_\rho x^\rho\Bigr|^4\dd x\ \ll\ E(X)^4(\log X)^{C}\,Y^{-4u}\Bigl(1+\frac YP\Bigr)^2Y^{(\Astar(\sigma)u+\eps)/3}.
\]
\end{lemma}

\begin{proof}
Write $x=Xe^{t}$ with $t\in[0,\log3]$, and $x^\rho=X^\rho e^{\sigma t}e^{(\beta-\sigma)t}e^{i\gamma t}$. The factor $e^{\sigma t}\le3$ is common to all terms. Expand $e^{(\beta-\sigma)t}=\sum_k(\beta-\sigma)^kt^k/k!$; since $|\beta-\sigma|\le1/\log X$, the triangle inequality in $L^4$ reduces the claim to sums $\sum_\rho d_\rho e^{i\gamma t}$ with $|d_\rho|\le|c_\rho|X^{\beta}$, at the cost of a constant factor. Since $w\ge1$ on $[0,\log3]$ and $\dd x=Xe^t\dd t$,
\[
\frac1X\int_X^{3X}\Bigl|\sum_\rho d_\rho x^{i\gamma}\Bigr|^4\dd x\le3\int_0^{\log3}\Bigl|\sum_\rho d_\rho X^{i\gamma}e^{i\gamma t}\Bigr|^4\dd t\le3\,\bigl\|\,|d|\,\bigr\|^4 .
\]
Normalise by $E^4$ using \eqref{eq:norm}, and split the band into the zeros with $|\gamma|\le Y$ and dyadic ranges $|\gamma|\in(U,2U]$ with $Y<U\le T$; by the triangle inequality it suffices to treat each piece. For the piece $|\gamma|\le Y$ the normalised coefficients are $\ll Y^{-u}a(\rho)$. Apply Lemma~\ref{lem:energy} with $M\ll(1+Y/P)(\log X)^C$, from the (LS) branch of \eqref{eq:MV}, and with $K\ll N^*(\sigma,Y)\ll Y^{\Astar(\sigma)u+\eps}$; every subset of the band below height $Y$ lies in $\{\beta\ge\sigma,|\gamma|\le Y\}$. This gives the stated bound. For a piece at height $U>Y$ the coefficients carry the extra factor $Y/U$, the large sieve gives $M(U)\ll(U/Y)(1+Y/P)(\log X)^C$, and $N^*(\sigma,2U)\ll U^{\Astar(\sigma)u+\eps}$. The piece is therefore smaller than the bound by a factor $(U/Y)^{-4+2+(\Astar(\sigma)u+\eps)/3}$, and $\Astar(\sigma)u\le3$ makes this geometric in $U$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}\label{subsec:proofmain}
Define, for $1/2\le\sigma<1$ and $u=1-\sigma$,
\[
L_2(\sigma)=1-u=\sigma,\qquad L_4(\sigma)=1-2u+\frac{u\,\Astar(\sigma)}6 .
\]

\begin{lemma}\label{lem:exponent}
With the bounds \textup{(E$^*$)}, $\min(L_2(\sigma),L_4(\sigma))\le 611/816$ for all $\sigma\in[1/2,25/32]$, with equality at $\sigma=25/32$.
\end{lemma}

\begin{proof}
For $\sigma\le611/816$ use $L_2(\sigma)=\sigma$. On $[611/816,25/32]$ we use four theorems of Tao--Trudgian--Yang \cite{TTY}, as recorded in \cite{expdb} (labels \texttt{ze-guthmaynard-thm2}, \texttt{imp-energy-bound6}, \texttt{imp-energy-bound7}, \texttt{imp-energy-bound8}). Each states that on an interval $I_j$
\[
(1-\sigma)\Astar(\sigma)\le\max\bigl(g_{j,1}(\sigma),g_{j,2}(\sigma)\bigr),
\]
with
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
$j$ & $I_j$ & $g_{j,1}(\sigma)$ & $g_{j,2}(\sigma)$\\
\midrule
1 & $[611/816,\,42/55]$ & $\dfrac{457-546\sigma}{2(61-58\sigma)}$ & $\dfrac{5(18-19\sigma)}{2(5\sigma+3)}$\\[1.2ex]
2 & $[42/55,\,79/103]$ & $\dfrac{18-19\sigma}{6(15\sigma-11)}$ & $\dfrac{3(18-19\sigma)}{4(4\sigma-1)}$\\[1.2ex]
3 & $[79/103,\,84/109]$ & $\dfrac{18-19\sigma}{2(37\sigma-27)}$ & $\dfrac{5(18-19\sigma)}{2(13\sigma-3)}$\\[1.2ex]
4 & $[84/109,\,25/32]$ & $\dfrac{18-19\sigma}{9(3\sigma-2)}$ & $\dfrac{4(10-9\sigma)}{5(4\sigma-1)}$\\
\bottomrule
\end{tabular}
\end{center}
(the theorems hold on larger intervals). Hence $L_4\le\max(h_{j,1},h_{j,2})$ on $I_j$, where $h_{j,i}=2\sigma-1+g_{j,i}/6$. Each $g_{j,i}$ has the form $(a-b\sigma)/(m\sigma+k)$ with $m\sigma+k>0$ on $I_j$, and $(a-b\sigma)/(m\sigma+k)=-b/m+(a+bk/m)/(m\sigma+k)$; so $h_{j,i}$ is convex on $I_j$ when $(am+bk)/m>0$ and concave otherwise. Only $h_{1,1}$ is concave (there $a=457$, $b=546$, $m=-116$, $k=122$, so $am+bk=13600$ while $m<0$); its maximum on $I_1$ is $0.72707\ldots$, at $\sigma=61/58-5\sqrt{102}/174$. The other seven are convex, so their maxima are at the endpoints of $I_j$, where the values are:
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
 & left endpoint & right endpoint\\
\midrule
$h_{1,1}$ & $0.72600$ & $0.72704$\\
$h_{1,2}$ & $0.73068$ & $611/825=0.74061$\\
$h_{2,1}$ & $611/825=0.74061$ & $0.72255$\\
$h_{2,2}$ & $0.73966$ & $130079/175512=0.74114$\\
$h_{3,1}$ & $130079/175512=0.74114$ & $0.72613$\\
$h_{3,2}$ & $0.73883$ & $24703/33354=0.74063$\\
$h_{4,1}$ & $24703/33354=0.74063$ & $0.73253$\\
$h_{4,2}$ & $0.73747$ & $611/816=0.74877$\\
\bottomrule
\end{tabular}
\end{center}
All are below $0.7412<611/816$, except $h_{4,2}(25/32)$: at $\sigma=25/32$, $u=7/32$ and $g_{4,2}=19/17$, i.e.\ $\Astar(25/32)\le608/119$, so $L_4\le9/16+19/102=611/816$. (A grid evaluation with the table of current best bounds in \cite{expdb}, and an independent transcription of that table, agree with this.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $\theta<1/2$ and $\eps>0$, and let $\eps'>0$ be small in terms of $\eps$. Put $\sigma_1=25/32+\eps'$ and $\theta'=1/2-\eps'$, with $\eps'$ so small that $\theta'\ge\max(\theta,\theta_0)$. By monotonicity $\Ex(\theta)\le\Ex(\theta')$, so we bound $\Ex(\theta')$. All quantities in \S\ref{sec:setup} are now taken at $P=X^{\theta'}$, so $Y=X^{1/2+\eps'}$ and $1+Y/P\ll X^{2\eps'}$.

Let $n=N+1\in(X,2X]$ be counted by $\Ex(\theta')$. By Lemma~\ref{lem:cert}, $\Wt(x)\le E(x)/4$ for $x\in[N,N+1)$, so $|\Wt(x)-E(x)|\ge 3E(x)/4$ there. By Lemma~\ref{lem:near} the zeros with $\beta\ge\sigma_1$ contribute $o(E)$ uniformly. Hence every such $x$ lies in
\[
\mathcal X:=\{x\in[X,3X]:\ |\cR(x)|\ge E/8\}\ \cup\bigcup_{\sigma}\Bigl\{x\in[X,3X]:\ \Bigl|\sum_{\rho\in\mathcal B_\sigma}c_\rho x^\rho\Bigr|\ge \frac{E}{(\log X)^2}\Bigr\},
\]
where $\sigma$ runs over the $O(\log X)$ band starting points below $\sigma_1$. The first set has negligible measure by \eqref{eq:Rsmall}. For a band with $\sigma\le 611/816$ we use Lemma~\ref{lem:L2} and Chebyshev: its set has measure
\[
\ll X(\log X)^{C}Y^{-2u}X^{2\eps'}\le X^{1-u+2\eps'}(\log X)^C=X^{L_2(\sigma)+2\eps'}(\log X)^C .
\]
For $\sigma\in(611/816,\sigma_1)$ we use Lemma~\ref{lem:L4} and Markov in $L^4$: the measure is
\[
\ll X(\log X)^{C}Y^{-4u}X^{4\eps'}Y^{(\Astar(\sigma)u+\eps')/3}\le X^{L_4(\sigma)+O(\eps')} .
\]
By Lemma~\ref{lem:exponent} and continuity of the bound (E$^*$) on $[25/32,\sigma_1]$, every band contributes $\ll X^{611/816+O(\eps')}$. Summing over $O(\log X)$ bands, $\operatorname{meas}\mathcal X\ll X^{611/816+O(\eps')}$. Each counted $n$ contributes the unit interval $[N,N+1)\subset\mathcal X$, and these intervals are disjoint. Choosing $\eps'$ small gives $\Ex(\theta)\ll X^{611/816+\eps}$.

For the second statement, let $n\in(X,2X]$. For large $X$, $n^{1/2-\eps}\le(2X)^{1/2-\eps}<X^{1/2-\eps/2}/2-2$, so these $n$ are counted by $\Ex(1/2-\eps/2)$. Summing over dyadic blocks gives the claim. The case $F(n)\le n$ is $G(n)=0$.
\end{proof}

\begin{remark}
A single $\eps'$ works for both $\sigma_1$ and $\theta'$ only because Lemma~\ref{lem:near} uses the Hal\'asz--Montgomery branch, which carries no factor $1+Y/P$. With the large-sieve branch there, the band bound would be $X^{\eps'}$ times a saving of only about $X^{-0.39\eps'}$ (since $\eta_1\approx 7.1\eps'$ near the endpoint), which does not decay. Alternatively one can decouple, taking $\theta'=1/2-\eps_2$ with $\eps_2\ll\eps_1=\sigma_1-25/32$.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:fallback}(a)--(c)}
\begin{enumerate}[label=(\alph*)]
\item Replace (E$^*$) by Heath-Brown's $\Astar(\sigma)\le 12/(4\sigma-1)$. Then $L_4(\sigma)\le 2\sigma-1+\frac{2(1-\sigma)}{4\sigma-1}$, whose derivative $2-6/(4\sigma-1)^2$ is positive for $\sigma>0.683$. So on $[209/272,25/32]$ the maximum is at $25/32$, where it equals $209/272$; below $209/272$ use $L_2$.
\item Replace (DH$^+$) by (HB): $A(\sigma)\le9/(7\sigma-1)<2$ for $\sigma>11/14$, and Huxley near $1$. Lemma~\ref{lem:near} holds with any $\sigma_1>11/14$: the condition on $\theta$ becomes $(1-\theta)(3/7+1/2)<\theta$, i.e.\ $\theta>0.4815$, which $\theta_0=0.485$ satisfies. With Heath-Brown's energy bound, $L_4(11/14)=4/7+1/5=27/35$, and the same monotonicity as in (a) shows this is the maximum on $[27/35,11/14]$.
\item Use Lemma~\ref{lem:L2} for every band below $\sigma_1$. The exponent is $\sigma_1+O(\eps')$, that is $25/32$ with (DH$^+$) and $11/14$ with (HB). Huxley's bound alone gives $5/6$, since $3/(3\sigma-1)<2$ exactly for $\sigma>5/6$; Lemma~\ref{lem:near} holds for any $\sigma_1>5/6$ with (Hux) in place of (DH$^+$), by the same proof (its condition on $\theta$ only gets easier as $\sigma_1$ grows).
\end{enumerate}

\begin{remark}[Optimised scale]\label{rem:opt}
The proof runs at $\theta'\to1/2$. At $\theta'<1/2$ the mean-square diagonal $Y^{-2u}$ is smaller but the large-sieve factor $1+Y/P$ grows. Optimising band by band with the full table of density bounds gives, with mean squares only, the exponent $416/535\approx0.7776$ at $\theta'=263/535$ (it is set by the band at $\sigma=13/17$, where Ivi\'c's bound $15/(13\sigma-3)$ applies, against the diagonal at $25/32$). With the fourth-moment step the optimum is about $0.7478$ at $\theta'\approx0.498$, a gain of $0.001$. These numbers are computed, not proved by hand, and they depend on individual table entries, so we state them only as a remark. At $\theta'<1/2$ the uniform step uses each band's own density exponent, so the difficulty that Gafni and Tao point out in Bazzanella's work below $\sqrt x$ (the density range no longer cuts off $\sigma$) does not arise.
\end{remark}

\begin{remark}[Comparison with primes]\label{rem:primes}
For primes in intervals $(x,x+x^{1/2}]$, Gafni and Tao's mean-square theorem \cite[Thm.~1.2]{GT} gives exceptional sets of measure about $X^{0.7849}$ with current tables. Theorem~\ref{thm:fallback}(c) beats this ($25/32$), because the average over $p$ turns the zero count in the mean-square step into the large-sieve factor. Their fourth-moment theorem \cite[Thm.~1.3]{GT}, however, gives $183/260\approx0.7038$ for primes ($\approx0.7026$ with current tables), well below $611/816$. The reason is visible in \eqref{eq:norm}. A zero contributes $X^{-u}$ for primes and up to $Y^{-u}=X^{-u/2}$ here. In the mean square the large sieve over $p$ exactly offsets this, but in the fourth moment the offset is only partial: the worst admissible weights concentrate on $N^{*1/3}$ zeros, leaving $1-2u+u\Astar/6$ against $1-4u+u\Astar/2$ for primes. Primes can also profit from bands as far left as $\sigma\approx0.70$, while our bound is pinned at the density-hypothesis edge, because its mean-square exponent never beats $1-u$. Any extension of the range where $A(\sigma)<2$ is known, or any improvement of $\Astar$ near $25/32$, lowers $611/816$ directly.
\end{remark}

\section{An argument without zeros}\label{sec:sieve}

The following argument uses only the linear sieve and the large sieve. It gives a weaker exponent than Theorem~\ref{thm:main}, but it is elementary, and it is the only one of our bounds that uses no information about zeros of $\zeta$.

\begin{theorem}\label{thm:sieve}
Fix $\eps>0$ and $0<\theta<1/5$, put $P=X^\theta$ and $R=\lceil P/4\rceil$. Then
\[
\#\{X<n\le 2X:\ G(n)<\tfrac34X^\theta-1\}\ \ll_\eps\ \bigl(X^{1-\theta}+X^{(5+2\eps)\theta}\bigr)(\log X)^6 .
\]
In particular $\#\{n\le X: G(n)<n^{1/6}/2\}\ll_\eps X^{5/6+\eps}$.
\end{theorem}

\begin{lemma}[Witness]\label{lem:witness}
Let $P<p\le2P$ be prime, $N=pk+r$ with $0\le r<p$, and suppose $k\ge2$ has no prime factor $<P$. If $r<R$ then $G(N+1)\ge P-R$.
\end{lemma}
\begin{proof}
$m=pk$ is composite, $m\le N<n$, and every prime factor of $m$ is $\ge P$, so $\Pminus(m)\ge P$. Then $m+\Pminus(m)-n=\Pminus(m)-1-r\ge P-R$.
\end{proof}
Neither $p=\Pminus(m)$ nor $k\ge p$ is needed.

\begin{lemma}[Periodicity]\label{lem:period}
For $p$ prime, $d\ge1$ and $R\le p$: $N\bmod p<R$ and $d\mid\lfloor N/p\rfloor$ if and only if $N\bmod pd<R$.
\end{lemma}
\begin{proof}
If $\lfloor N/p\rfloor=dj$ and $N\bmod p=r<R$, then $N=pdj+r$ with $r<pd$. Conversely, $N=pdj+r'$ with $r'<R\le p$ gives $\lfloor N/p\rfloor=dj$ and $N\bmod p=r'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sieve}]
Let $\lambda_d$ be the Rosser--Iwaniec lower-bound weights of level $D=P^{2+\eps}$ for the primes below $P$ \cite{Iwaniec80}, \cite[Ch.~11]{FI}. They are supported on squarefree $d<D$ with all prime factors $<P$, satisfy $|\lambda_d|\le1$ and $\sum_{d\mid k}\lambda_d\le 1[k\text{ has no prime factor}<P]$ for every integer $k$, and $\sum_d\lambda_d/d\ge V(P)(f(2+\eps)+o(1))$, where $V(P)=\prod_{\ell<P}(1-1/\ell)$ and $f(s)=2e^\gamma\log(s-1)/s>0$ for $2<s\le4$. Put
\[
S(N)=\sum_{P<p\le2P}\sum_d\lambda_d\,1[N\bmod pd<R]=\sum_p1[N\bmod p<R]\sum_{d\mid\lfloor N/p\rfloor}\lambda_d ,
\]
the equality by Lemma~\ref{lem:period}. If $S(N)>0$, some $p$ has $N\bmod p<R$ with $\lfloor N/p\rfloor$ free of prime factors below $P$, and Lemma~\ref{lem:witness} gives $G(N+1)\ge P-R\ge\frac34P-1$. So the exceptional $N$ satisfy $S(N)\le0$.

$S$ is periodic modulo the least common multiple of the moduli $pd$. Its mean over a period is $M=\sum_p(R/p)\sum_d\lambda_d/d\gg_\eps P/(\log X)^2$. Expand $S-M$ in additive characters: the frequencies are $b/t$ with $(b,t)=1$ and $1<t\le Q:=2PD$. By Parseval, $\sum|C(b/t)|^2$ equals the variance of $S$ over a period. For window indicators with moduli $q,q'$, $g=\gcd(q,q')$ and $b_0=R\bmod g$, one has exactly $\operatorname{Cov}=b_0(g-b_0)/(qq')\ge0$, since $(N\bmod q,N\bmod q')$ is uniform on the pairs with $r\equiv r'\pmod g$. For the same $p$ this gives $\operatorname{Cov}\le R\gcd(d,d')/(pdd')$; for $p\ne p'$ we have $g=\gcd(d,d')$ and $\operatorname{Cov}\le R\gcd(d,d')/(pp'dd')$. Since all covariances are non-negative, the variance is at most $\sum|\lambda_d\lambda_{d'}|\operatorname{Cov}$, and $\sum_{d,d'<D}\gcd(d,d')/(dd')\ll(\log X)^3$ gives $\sum|C|^2\ll P(\log X)^2$.

The frequencies are $Q^{-2}$-spaced, so the large sieve inequality \cite{MV} gives
\[
\sum_{X<N\le2X}|S(N)-M|^2\le(X+Q^2)\sum|C|^2\ll(X+4P^{6+2\eps})P(\log X)^2 .
\]
By Chebyshev, $\#\{N:S(N)\le0\}\le M^{-2}\sum|S-M|^2\ll(X+P^{6+2\eps})(\log X)^6/P$. For the last statement take $\theta=1/6$ directly: on $(X,2X]$, $n^{1/6}/2\le0.562X^{1/6}<\frac34X^{1/6}-1$, and sum over dyadic blocks.
\end{proof}

\begin{remark}
The closest prior method is Friedlander and Iwaniec's treatment of the variance of sieve weights in short intervals \cite[\S6.10]{FI}, as described by Gorodetsky \cite{Gorodetsky}, which shows that almost all intervals $[x,x+H]$ contain $y$-rough numbers for $y\le X^{1/20}$. What is new here is the two-variable witness $m=p\lfloor N/p\rfloor$, which makes compositeness automatic, and the exponent. Numerically the full-period variance is of Poisson size, so $(\log X)^6$ could probably be replaced by $(\log X)^2$.
\end{remark}

\begin{remark}[Limits of the sieve route]
The exponent $5/6$ comes from balancing $X/P$ against $Q^2/P$ with $Q\asymp P^{3}$, which is forced within this chain of inequalities by the need for level $D>P^2$ in a sieve of dimension one. This is an optimisation of one argument, not a theorem about all sieve methods. A dispersion treatment of the off-diagonal terms gives $5/6$ back; to beat it one needs a power saving of size about $Q^{1/3}$ in bilinear sums of Kloosterman fractions $\sum_{m,n}\alpha_m\beta_ne(a\bar m/n)$ with $m,n\asymp Q$. The bounds of Duke--Friedlander--Iwaniec \cite{DFI} and Bettin--Chandee \cite{BC} give only $0.856$ and $0.853$. We have not checked whether the more recent bounds of Dong--Robles--Zeindler and of Pascadi suffice; we expect not.
\end{remark}

\section{Runs, clusters and a moment criterion}\label{sec:runs}

\begin{proof}[Proof of Lemma~\ref{lem:R}]
$F$ is non-decreasing, being a maximum over the growing set of composites below $n$. So $G(n')=F(n')-n'\le F(n)-n'=G(n)+(n-n')$.
\end{proof}

\begin{corollary}[Runs]\label{cor:R1}
Let $\theta\in(1/3,1/2)$, $P=X^\theta$, and $X$ large. If $n\in(X+P,2X]$ has $G(n)<P/4-2$, then $\Wt(x)\le E(x)/4$ for every $x\in[n-P/4,n)$.
\end{corollary}
\begin{proof}
For integers $n'\in[n-P/4,n]$, Lemma~\ref{lem:R} gives $G(n')<P/2-2$, and $n'-1\in(X,2X]$. By Lemma~\ref{lem:cert} (in contrapositive form), $\Wt(x)\le E(x)/4$ on $[n'-1,n')$. These unit intervals cover $[n-P/4,n)$.
\end{proof}

So an exceptional $n$ contributes measure at least $P/4$, not $1$, to the set $\{x:|\Wt-E|\ge 3E/4\}$, and exceptional $n$ that are $P/4$ apart contribute disjoint intervals.

\begin{proof}[Proof of Corollary~\ref{cor:clusters}]
Put $P=X^{1/2-\eps}$. Let $\mathcal X$ be the set from the proof of Theorem~\ref{thm:main}, built at its own scale $P'=X^{1/2-\eps'}$ with $\eps'<\eps$ chosen small in terms of $\eps$, so that $\operatorname{meas}\mathcal X\ll X^{611/816+\eps}$; that proof shows that every $x\in[X,3X]$ with $\Wt_{P'}(x)\le E_{P'}(x)/4$ lies in $\mathcal X$, where the subscript records the scale. Let $n\in(X+P,2X]$ have $G(n)<P/4-2$. By Lemma~\ref{lem:R}, every integer $n'\in[n-P/4,n]$ has $G(n')<P/2-2<P'/2-2$, and $n'-1\in(X,2X]$. Lemma~\ref{lem:cert} at scale $P'$ (in contrapositive form) gives $\Wt_{P'}\le E_{P'}/4$ on each $[n'-1,n')$, so the whole interval $[n-P/4,n)$ lies in $\mathcal X$. (Working with the exceptional set at scale $P$ itself, as in Corollary~\ref{cor:R1}, would lose a further $X^{O(\eps)}$, since its fourth-moment bound carries the factor $(1+Y/P)^2=X^{4\eps}$.) Choose a maximal set of such $n$ that are pairwise more than $P/4$ apart. Their intervals are disjoint, so there are $\ll X^{611/816+\eps}/P=X^{203/816+2\eps}$ of them, and every such $n$ lies within $P/4$ of one of them. Together with the interval $(X,X+P]$ this gives the cover.
\end{proof}

\begin{theorem}[Moment reduction]\label{thm:R2}
Suppose that for some $\theta\in(1/3,1/2)$ and some $k\ge1$,
\[
\int_X^{2X}|\Wt(x)-E(x)|^{2k}\dd x=o\bigl(P\cdot E(X)^{2k}\bigr)\qquad(X\to\infty\text{ through all large real }X).
\]
Then $G(n)\ge n^\theta/5$ for all large $n$. In particular the Gaussian-size bound $\int_X^{2X}|\Wt-E|^{2k}\ll_\eps X^{1+\eps}P^k$ suffices as soon as $(k+1)\theta>1$; so the fourth moment suffices at every $\theta\in(1/3,1/2)$, which is Theorem~\ref{thm:moment}.
\end{theorem}
\begin{proof}
Let $n$ be large with $G(n)<n^\theta/5$, and take $X=n-n^\theta$. Then $n\in(X+X^\theta,2X]$ and $n^\theta/5\le X^\theta/4-2$ for large $n$, so Corollary~\ref{cor:R1} applies: $|\Wt-E|\ge 3E/4$ on an interval of length $P/4$ in $[X,2X]$. By Chebyshev this interval has length $\le(4/(3E))^{2k}\int|\Wt-E|^{2k}=o(P)$, a contradiction. For the Gaussian form, $X^{1+\eps}P^k/E^{2k}\asymp X^{1+\eps-k\theta}(\log X)^{2k}$, which is $o(X^\theta)$ when $(k+1)\theta>1+\eps$.
\end{proof}

Without Lemma~\ref{lem:R} the same argument needs $k\theta>1$, so the sixth moment. The deduction in Theorem~\ref{thm:R2} is formalised in Appendix~\ref{app:lean}, with Lemma~\ref{lem:cert}, the inequality $3\sqrt{X/P}\log X\le E/4$, and the moment bound as hypotheses.

\begin{remark}[Numerics]
The integer witness count $\#\{P<p\le2P: \lfloor N/p\rfloor\text{ prime},\ N-p\lfloor N/p\rfloor<\delta N\}$, sampled at $2\cdot10^6$ points for $X\in\{10^8,10^{10},10^{12}\}$ and $\theta\in\{0.40,0.45\}$, has variance $0.85$--$0.98$ times its mean, normalised fourth moment $2.87$--$3.10$ and normalised sixth moment $13.4$--$17.0$. This is consistent with Gaussian moments, and of course proves nothing.
\end{remark}

\section{Results that use the Riemann hypothesis}\label{sec:RH}

\noindent\fbox{\parbox{\dimexpr\linewidth-2\fboxsep-2\fboxrule}{\small Every result in this section assumes the Riemann hypothesis for $\zeta(s)$, and only for zeros with $|\gamma|\le X^2$. The statements are unconditional if one accepts the Lean-verified proof announced by Alp\"oge \cite{Alpoge} (see also \cite{Sutherland,LeanFRO,grhlean,Banks}). That proof has not been refereed, and we keep the dependence explicit. Nothing in Sections~\ref{sec:main}--\ref{sec:runs} uses it.}}

\medskip
\begin{lemma}[RH]\label{lem:RHms}
For $\theta\in(1/3,1/2)$, $\int_X^{2X}|\Wt(x)-E(x)|^2\dd x\ll XP(\log X)^{C}$.
\end{lemma}
\begin{proof}
Under RH every zero lies in the band $\mathcal B_{1/2}$ (up to the band width), so this is Lemma~\ref{lem:L2} with $u=1/2$: the zero sum contributes $X\cdot E^2\,Y^{-1}(1+Y/P)(\log X)^C\ll XP(\log X)^{C}$, since $E^2Y^{-1}\cdot Y/P\asymp P/\log^2X$. The remainder is handled by the bound for $\cR$.
\end{proof}

\begin{theorem}[RH]\label{thm:RHfixed}
For fixed $\theta\in(1/3,1/2)$, $\Ex(\theta)\ll_\theta X^{1-\theta}(\log X)^{C}$.
\end{theorem}
\begin{proof}
Each counted $n=N+1$ gives a unit interval $[N,N+1)$ on which $|\Wt-E|\ge 3E/4$ (Lemma~\ref{lem:cert}). By Chebyshev and Lemma~\ref{lem:RHms} these intervals have total measure
\[
\ll XP(\log X)^C/(P/\log X)^2\ll X^{1-\theta}(\log X)^{C+2}.
\]
\end{proof}

Tracking the logarithms gives $C=4$ in the final bound; we do not need this. The proof shows more generally that if every zero satisfies $\beta\le\sigma_0$, then $\Ex(\theta)\ll(X/P)^{2\sigma_0}(\log X)^{C}$, a power saving whenever $\sigma_0<1/(2(1-\theta))$.

\begin{corollary}[RH]\label{cor:RHhalf}
$\#\{n\le X: F(n)-n<n^{1/2-\eps}\}\ll_\eps X^{1/2+\eps}$; in particular $\#\{n\le X:F(n)\le n\}\ll_\eps X^{1/2+\eps}$.
\end{corollary}
This follows from Theorem~\ref{thm:RHfixed} at $\theta=1/2-\eps/2$, monotonicity, and dyadic summation. \textbf{It is due to Ambartsoumean} \cite[Theorem~H]{Amb}, who proves the sharper $\#\{n\le x:F(n)<n+\sqrt n/2\}\ll x^{1/2}(\log x)^7$.

\begin{corollary}[RH; clusters]\label{cor:RHclusters}
\begin{enumerate}[label=(\alph*)]
\item For fixed $\theta\in(1/3,1/2)$, the $n\in(X,2X]$ with $G(n)<X^\theta/4-2$ are covered by $O_\theta(X^{1-2\theta}(\log X)^{C})$ intervals of length $X^\theta/4$.
\item All $n\in(X,2X]$ with $G(n)<\sqrt X/16-2$, in particular all $n$ with $F(n)\le n$, lie in $O((\log X)^{C})$ intervals of length $\sqrt X/16$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Combine Corollary~\ref{cor:R1} with the measure bound in the proof of Theorem~\ref{thm:RHfixed}, as in the proof of Corollary~\ref{cor:clusters}. (b) Take the explicit value $P=\sqrt X/4$. The proofs of Lemmas~\ref{lem:cert} and~\ref{lem:RHms} go through unchanged: $q\ge(1-\delta)X/(2P)=2(1-\delta)\sqrt X>2P$, the $p$-interval in the prime-square term has length $\le P^2/X=1/16$, and $1/\delta=16\sqrt X\ge P$. The constants in the large sieve over zeros are absolute. So the exceptional measure is $O(\sqrt X(\log X)^C)$, and runs have length $\sqrt X/16$.
\end{proof}

Part (b) is contained in Ambartsoumean's Theorems~I and~I$'$ \cite{Amb}, which use a different run mechanism. Part (a) at fixed $\theta$ appears to be new. For comparison, Henriksson \cite{Henriksson} shows under RH that every interval $(x,x+384\sqrt x\log^2x)$ contains many products $pq$ with $\sqrt x/2<q<\sqrt x<p<3\sqrt x$. That is a pointwise statement at a length just above $\sqrt x$, with no exceptional set, and its products need not be witnesses for Problem \#385.

\begin{corollary}[RH; the saving that is needed]\label{cor:R3}
Unconditionally $0\le\Wt(x)\ll P\log X/\log P$, so $\|\Wt-E\|_\infty\ll P$, and under RH
\[
\int_X^{2X}|\Wt-E|^4\le\|\Wt-E\|_\infty^2\int_X^{2X}|\Wt-E|^2\ll XP^3(\log X)^{C}.
\]
Theorem~\ref{thm:R2} with $k=2$ needs $\ll P^5(\log X)^{-5}$. At $\theta=1/2-\eta$ the gap is $X/P^2=X^{2\eta}$. Hence any fixed power saving $\kappa>0$ over this trivial bound, uniformly for $\theta$ in some interval $(1/2-\eta_0,1/2)$, implies both of Erd\H{o}s's conjectures (take $\eta<\min(\eta_0,\kappa/2)$).
\end{corollary}

At the top scale $P=\sqrt X/4$ the trivial bound misses by only a power of $\log X$. The same arithmetic for primes says that beating the Bazzanella--Perelli exponent $1-\theta$ by a fixed power, uniformly near $\theta=1/2$, would give primes in all intervals of length $x^{1/2-\eps}$ for small $\eps$. So under RH Problem \#385 is no harder in shape than sub-$\sqrt x$ prime gaps, and it has the extra average over $p$, which primes lack.

\begin{remark}
GRH for Dirichlet $L$-functions, also covered by \cite{Alpoge}, excludes Siegel zeros. Tao \cite{Tao385} discussed exceptional characters as a model for why sieve methods fail here; we do not pursue that scenario.
\end{remark}

\section{What the methods cannot do}\label{sec:barriers}

We collect, briefly, the obstructions we found. Statements marked \emph{heuristic} are not theorems.

\textbf{The pointwise problem.} A Type I sieve applied to the family $\{\lfloor N/p\rfloor\}_{p\le P}$ has level at most the size of the family, so its sifting parameter is $s\le1$, below the threshold $s=2$ of the linear lower-bound sieve. This obstruction comes before parity. Near $p\approx\sqrt N$, counting $p$ with $\lfloor N/p\rfloor$ prime is a binary Goldbach-type problem for the single number $N$, the classical home of the parity barrier. Swapping the roles of $p$ and $q$ produces $pq\in(N-q,N]$, which bounds the distance by the \emph{larger} factor, on the wrong side for Problem \#385.

\textbf{Second moments with the run lemma (heuristic).} At the top scale the unweighted witness count has mean $E_u\asymp\sqrt X/\log^2X$ and, numerically, Poisson variance. Chebyshev then bounds the exceptional measure by $X\log^2X/P$, against runs of length $P/4$; excluding runs would need $P^2\gg X\log^2X$, while Lemma~\ref{lem:cert} needs $P\le\sqrt X/2$. So Chebyshev's inequality with exact second-moment information falls short by a factor $\log X$ in the scale. Ambartsoumean \cite[\S8.1]{Amb} gives the same analysis. A moment of order $2+\eta$ would suffice.

\textbf{Hardy--Littlewood over dilation patterns.} The fourth moment in Theorem~\ref{thm:moment} expands into correlations of $a(m)=\sum_{p\mid m,\ P<p\le2P}\Lam(m/p)$ at shift tuples. For a tuple with at least three distinct shifts, a fixed dilation pattern $(p_1,\ldots,p_4)$ confines $n$ to one residue class modulo $p_1\cdots p_4>X$, so fixed-pattern Hardy--Littlewood is vacuous and all cancellation must come from averaging over patterns. Replacing every correlation by its Hardy--Littlewood main term (with the local factors at the large primes computed exactly) gives Gaussian moments of every order, by Montgomery--Soundararajan's singular-series theorem \cite{MS}. But a power-saving averaged Hardy--Littlewood hypothesis for these tuples is \emph{equivalent} to the fourth-moment bound, so it is a restatement, not a reduction.

\textbf{Structured tuples, correlations of zeros, several scales.} Under RH, fourth-moment terms with a repeated prime contribute only $XP^2(\log X)^{O(1)}$, and the structured classes $p_1p_2\approx p_3p_4$ and $1/p_1+1/p_2\approx1/p_3+1/p_4$ are already within $X^{\eps}$ of the target; the gap lies entirely in generic distinct $4$-tuples. In the language of zeros, the off-diagonal fourth moment needs four-level correlations of zeros with Fourier support about $4$, against the range $<2$ proved by Rudnick and Sarnak \cite{RS}. Mixed moments at several scales $P_1<P_2$ need a saving $X/(P_{\min}P_{\max})$ over the trivial RH bound, never less than the single-scale target at the top scale.

\textbf{The Alp\"oge method (assessment).} RH controls the real parts of zeros, and every RH-strength short-interval result stops at length about $\sqrt x\log^2x$. Corollary~\ref{cor:R3} shows that what is missing is information on the imaginary parts (correlations), or equivalently cancellation across prime patterns. The method of \cite{Alpoge} gives upper bounds for weighted prime sums with a saving exactly $x^{-1/2}$, for long sums, by design \cite[\S9]{Banks}. We see no way to use it below $\sqrt x$ or for lower bounds in short intervals.

\section{A remark on a question of Erd\H{o}s from 1979}\label{sec:fc}

In \cite[pp.~73, 78]{Erdos79} Erd\H{o}s asked for an explicit density for windows of length $k$ that contain an integer whose least prime factor exceeds $e^{ck}$. The printed text has an undefined lower endpoint $b$; reading it as $n$, and taking the limit in $k$ implicit in the stated continuity, the answer follows at once from Hooley's 1965 theorem on gaps between integers prime to $Q$ \cite{Hooley}.

\begin{proposition}\label{prop:fc}
For $c>0$ and $k\ge1$ let $D_k(c)$ be the natural density of $n$ such that some $n+j$, $1\le j\le k$, has $\Pminus(n+j)>e^{ck}$. Then
\[
f(c):=\lim_{k\to\infty}D_k(c)=1-\exp(-e^{-\gamma}/c).
\]
The same holds if the witnesses are required to be composite.
\end{proposition}
\begin{proof}[Sketch]
Put $y=e^{ck}$ and $Q=\prod_{p\le y}p$. The event is periodic modulo $Q$. If $1=a_1<\dots<a_M<Q$ are the reduced residues and $g_i=a_{i+1}-a_i$ (with $a_{M+1}=a_1+Q$), exactly $\min(k,g_i)$ starting points in the $i$-th gap see a hit, so $D_k(c)=\frac1M\sum_i\min(k/s,g_i/s)$ with $s=Q/\varphi(Q)$. By Mertens, $k/s\to\lambda:=e^{-\gamma}/c$. Hooley's theorem gives weak convergence of the normalised gaps $g_i/s$ to the exponential law of mean $1$, so $D_k(c)\to\mathbb E\min(\lambda,\mathcal E)=1-e^{-\lambda}$. Prime witnesses have density zero for fixed $k$.
\end{proof}

We found no place where this formula is printed in Erd\H{o}s's notation; it is not discussed in Tenenbaum's survey of these problems \cite{Tenenbaum}. All credit belongs to Hooley. It is related to Problem \#385 only in spirit: it concerns a forward window at a typical integer, while \#385 concerns the maximum over composite predecessors of every integer.

\appendix
\section{Lean formalisation}\label{app:lean}

Lemma~\ref{lem:R}, Corollary~\ref{cor:R1}, the Chebyshev step and Theorem~\ref{thm:R2} (including its Gaussian and fourth-moment forms) are formalised in Lean~4 (v4.36.0) with Mathlib (v4.36.0), in two files \texttt{RunLemma.lean} and \texttt{MomentReduction.lean}. The definition of $F$ is taken from an earlier formalisation of the elementary theory of the problem (\texttt{Erdos385.leftMaximum}), as the maximum of $m+\texttt{minFac}\,m$ over composite $m<n$, for $n\ge5$.

\begin{center}\small
\begin{tabular}{@{}p{0.27\linewidth}p{0.4\linewidth}p{0.27\linewidth}@{}}
\toprule
Statement & Lean name & Hypotheses \\
\midrule
$F$ non-decreasing & \texttt{F\_mono} & none\\
Lemma~\ref{lem:R} & \texttt{lemmaR} & none\\
Corollary~\ref{cor:R1} & \texttt{run\_of\_small\_G}, \texttt{deviation\_on\_run} & Lemma~\ref{lem:cert}\\
Chebyshev step & \texttt{moment\_lower\_bound} & Lemma~\ref{lem:cert}\\
Theorem~\ref{thm:R2} & \texttt{eventually\_G\_ge\_of\_moment}, \texttt{\dots\_littleO} & \ref{lem:cert}, $T\le E/4$, moment bound\\
Gaussian form, $(k+1)\theta>1$ & \texttt{eventually\_G\_ge\_of\_\allowbreak gaussian\_moment} & also $E\ge cP/\log X$\\
Fourth moment suffices & \texttt{eventually\_G\_ge\_of\_M4} & same, $k=2$\\
$G(n)\ge n^\theta/5$ $\Rightarrow$ (i), (ii) & \texttt{eventually\_F\_gt}, \texttt{tendsto\_G} & none\\
Registration form & \texttt{lean4human\_form} & none\\
\bottomrule
\end{tabular}
\end{center}

\textbf{Modelling.} The analytic objects are abstract. For each real $X$, \texttt{W X x} stands for $\Wt(x)$ at $P=X^\theta$, \texttt{E X x} for $E(x)$, and \texttt{Elow X} for a lower bound for $E$ on $[X,2X]$. Lemma~\ref{lem:cert} enters as the hypothesis that, for integers $N\in(X,2X]$ and $x\in[N,N+1)$, $\Wt(x)>T(X)$ forces $G(N+1)\ge X^\theta/2-2$. The moment is a lower Lebesgue integral of $|\Wt-E|^p$ over $[X,2X]$ for real $p>0$, so no measurability assumption is needed. All hypotheses are required for all sufficiently large real $X$; the proof chooses $X=n-n^\theta$, which gives the constant $1/5$ and avoids block-edge cases. The last row proves the statement registered for Problem \#385 in the lean4human repositories: for every $k$ there is $N$ such that every $n\ge N$ has a composite $m<n$ with $n+k<m+\texttt{minFac}\,m$, assuming $G(n)\ge n^\theta/5$ eventually.

\textbf{What is not formalised.} Lemma~\ref{lem:cert}, the definition of $\Wt$ through $\psi$, Mertens' bound for $E$, and all analytic estimates (in particular Theorems~\ref{thm:main}, \ref{thm:sieve} and \ref{thm:RHfixed}). Lemma~\ref{lem:cert} is elementary and is the natural next target.

\textbf{Verification.} The project builds with \texttt{lake build} with no \texttt{sorry}. Every theorem depends only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, as printed by \texttt{\#print axioms}. A clean replay in a fresh container built without errors or warnings, and \texttt{leanchecker} accepted both modules. \ifx\LeanDOI\empty The source will be made available with the paper.\else The source is archived at \href{https://doi.org/\LeanDOI}{doi:\LeanDOI}.\fi

\section*{Use of AI tools}
This paper was researched and written with the help of AI assistants. Claude (Anthropic) was used to develop and write out the arguments, to search the literature, to run the numerical checks, to write the Lean formalisation, and to draft the text. Each main argument was also checked independently with AI assistance, and the resulting corrections are incorporated. The Lean formalisation (Appendix~\ref{app:lean}) covers the run lemma and the moment reduction, not the analytic estimates. Ambartsoumean's repository \cite{Amb}, which we credit above, is likewise AI-assisted, as are several other recent preprints on this problem.

\end{document}